\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Exact Price of Envy-Freeness and Bounds for Proportionality in Connected Cake Cutting},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\PROP}{\mathrm{PROP}}
\newcommand{\EF}{\mathrm{EF}}
\newcommand{\eps}{\varepsilon}
\newcommand{\grid}{\mathcal C}
\newcommand{\Bset}{\mathcal B}
\allowdisplaybreaks[1]

\title{The Exact Price of Envy-Freeness and Bounds\\
for Proportionality in Connected Cake Cutting}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the worst-case loss in utilitarian welfare when each of \(n\)
agents must receive one interval of a cake. For \(r=\sqrt n\ge 1000\),
we determine the price of envy-freeness by a finite maximization over
integer cut counts. Its value is \(r/2+1+O(1/r)\). The upper bound
follows by optimizing the counts of cuts inside the intervals of a
welfare maximizer. For sharpness, we construct valuations for which
every envy-free allocation has the same cuts. For proportionality we
obtain a lower bound of \(r/2+3/4-O(1/r)\) by giving agents private
intervals worth just under their proportional shares. We prove an upper
bound of \(r/2+3/4+42/r\) under a Hall condition that permits agents
to reserve parts of their optimal intervals while leaving acceptable
cells for the other agents. In general, if the proportionality ratio
exceeds \(r/2+3/4\) by a fixed positive amount along a sequence, every
envy-free partition admits \(\Omega(r)\) disjoint profitable exchanges
for which every nonempty selection leaves a matching deficiency.
The unrestricted additive constant for proportionality remains open.
\end{abstract}

\section{Introduction}

How much welfare can be lost when a cake must be divided fairly and
each agent must receive a single interval? The answer depends on what
each agent may demand. Proportionality guarantees a fraction \(1/n\)
of the total value in the agent's own measure. Envy-freeness allows
the agent to compare the assigned interval with every other interval.
For both requirements, Aumann and Dombb~\cite{AD10,AD15} obtained
bounds with leading term \(\sqrt n/2\) and an additive gap of one.
We determine the price of envy-freeness exactly for sufficiently large
\(n\) and narrow the additive gap for proportionality to \(1/4\).

The distinction between the two requirements arises already at a
single cut. If an optimal interval crosses several cells of an
envy-free partition, each cell contributes at most the value of the
agent's assigned piece. This gives an upper bound in terms of the
number of cuts inside the optimal interval. Two consecutive optimal
intervals can each receive a substantial contribution from the cell
containing their common endpoint. We show that this possibility is
essential to the exact envy-free price. Under proportionality, the
two agents can often divide that cell and its predecessor at a gain.
The issue is whether the displaced agents can still receive their
shares.

\subsection{Model and results}

There are \(n\ge 2\) agents, indexed by \([n]=\{1,\ldots,n\}\).
Agent \(i\) has a nonatomic Borel probability measure \(v_i\) on
\([0,1]\). An allocation \(X\) consists of ordered cuts
\(0=q_0\le q_1\le\cdots\le q_n=1\) and a bijective assignment of the
resulting intervals to the agents. We write \(X_i\) for the interval
assigned to \(i\), disregarding endpoints. We allow zero lengths in
the unconstrained problem. Perturbing the length vector toward equal
lengths shows that this gives the same supremum as requiring positive
lengths.

Welfare is \(\sum_i v_i(X_i)\). We denote its unconstrained maximum
by \(\OPT\), its maximum subject to \(v_i(X_i)\ge 1/n\) for all \(i\)
by \(\PROP\), and its maximum subject to \(v_i(X_i)\ge v_i(X_j)\)
for all \(i,j\) by \(\EF\). Lemma~\ref{lem:exist} establishes
attainment. Envy-freeness implies proportionality by averaging,
so \(\OPT\ge\PROP\ge\EF\ge1\). The two prices are
\[
 P_n=\sup_v\frac{\OPT}{\PROP},
 \qquad E_n=\sup_v\frac{\OPT}{\EF},
 \qquad r=\sqrt n,
\]
where the suprema range over all profiles \(v=(v_1,\ldots,v_n)\).
Throughout the paper an \emph{optimal} allocation maximizes
unconstrained welfare.

\begin{theorem}[Envy-freeness]\label{thm:ef}
For \(r\ge1000\),
\[
 E_n=
 \max_{\substack{1\le k<n,\ d_1,\ldots,d_k\in\mathbb Z_{\ge1}\\
                  d_1+\cdots+d_k=n-1}}
 \frac{k+(n-k)/n}{(n-k)/n+\displaystyle\sum_{i=1}^k 1/(d_i+1)}
 =\frac r2+1+O(1/r).
\]
For each \(k\) the maximum is attained by counts differing by at most
one.
\end{theorem}

To state our proportionality result, fix an optimal allocation \(Y\)
and a \emph{grid} \(\grid=(C_1,\ldots,C_n)\), a partition into
positive-length intervals in spatial order. Put
\[
 w_i=\max_{j\in[n]}v_i(Y_i\cap C_j).
\]
We call the \(m\) agents with \(w_i\ge1/n\) \emph{specialists} and
the others \emph{background agents}. These roles depend on \(Y\)
and \(\grid\). A specialist can secure a proportional share inside a
single cell while staying in its optimal interval.

For a nonempty set \(S\) of background agents, let
\[
 N(S)=\{j\in[n]: v_i(C_j)\ge1/n\text{ for some }i\in S\}.
\]
Let \(\rho(S)\) be the maximum size of a matching between specialists
and indices in \(N(S)\), with edge \(ij\) whenever
\(v_i(Y_i\cap C_j)\ge 1/n\). Consider the following three conditions,
where \(S\) always ranges over nonempty sets of background agents.
\begin{align}
 v_i(C_j)&=1/n &&\text{for all background agents \(i\) and all \(j\)},\label{eq:equal}\\
 |N(S)|&\ge |S|+m &&\text{for every \(S\)},\tag{1a}\label{eq:slack}\\
 |N(S)|&\ge |S|+\rho(S) &&\text{for every \(S\)}.\tag{1b}\label{eq:hall}
\end{align}
Under \eqref{eq:equal}, each \(N(S)\) has size \(n\ge |S|+m\),
giving \eqref{eq:slack}. Since \(\rho(S)\le m\), this in turn
implies \eqref{eq:hall}.
Write \(P_n^{(1)},P_n^{(1a)},P_n^{(1b)}\) for the suprema defining
\(P_n\) restricted to profiles admitting \emph{some} optimal \(Y\)
and grid satisfying the corresponding condition. The grid need not be
envy-free.

\begin{theorem}[Proportionality]\label{thm:prop}
For general profiles,
\[
 \frac r2+\frac34-O(1/r)\le P_n\le E_n=\frac r2+1+O(1/r).
\]
For \(r\ge1000\) the restricted prices satisfy
\[
 \frac r2+\frac34-O(1/r)
 \le P_n^{(1)}\le P_n^{(1a)}\le P_n^{(1b)}
 \le \frac r2+\frac34+\frac{42}{r}.
\]
\end{theorem}

Condition~\eqref{eq:hall} permits each specialist to choose any
qualifying fragment \(Y_i\cap C_j\). After removing all cells used
by these choices, the remaining cells still allow a proportional
assignment to the background agents. Section~\ref{sec:restricted}
proves the equivalence and shows why it also permits simultaneous
changes involving two cells.

Our last result describes what must go wrong on an envy-free grid if
the general price exceeds the restricted asymptotic bound. A
\emph{two-cell exchange} for \(i,j\) partitions two consecutive cells
into two intervals, one for each of \(i,j\). Its gain is their new
combined utility minus their original combined utility. The agents
who originally owned the cells may have to be reassigned.

\begin{theorem}[Necessary matching obstruction]\label{thm:obstruction}
Fix \(0<\eps<1/4\). Suppose that along a sequence of profiles with
\(n\to\infty\),
\[
 \frac{\OPT}{\PROP}>R=\frac r2+\frac34+\eps.
\]
For any optimal \(Y\) and any envy-free \(X\), put
\[
 x_i=v_i(X_i),\qquad y_i=v_i(Y_i),\qquad
 H=\{i:y_i>Rx_i\},\qquad L=[n]\setminus H.
\]
Let \(L_0\) consist of those \(i\in L\) for which at most \(\sqrt r\)
cuts of \(X\) lie strictly inside \(Y_i\). Then
\(|H|=(1+o(1))r\) and \(|L\setminus L_0|=O(\sqrt r)\).

For all sufficiently large \(n\) there are \(\Omega_\eps(r)\)
agent-disjoint pairs, each consecutive in the spatial order of \(H\)
in \(Y\), with the following properties.
\begin{enumerate}
\item Each pair admits a two-cell exchange on \(X\) giving each
participant at least \(1/n\) and yielding gain at least
\[
 \PROP-\sum_{i=1}^n x_i+\sum_{i\in L_0}(x_i-1/n)+\frac{\eps}{2r}.
\]
The two-cell sets are mutually disjoint. Each cell used by a pair
belongs in \(X\) to a member of that pair or to an agent in \(L_0\).
\item For every nonempty subcollection of these exchanges, remove
the participating agents and the cells used. There is no matching
of all remaining agents to remaining cells giving each \(i\in L_0\)
at least \(1/n\) and each other remaining agent at least \(x_i\).
In particular, after fixing the original cells of all remaining
agents outside \(L_0\), some subset of \(L_0\) has fewer available
cells acceptable at \(1/n\) than its cardinality.
\end{enumerate}
\end{theorem}

\subsection{Prior work and proof strategy}

Caragiannis, Kaklamanis, Kanellopoulos, and
Kyropoulou~\cite[Theorem~2]{CKKK} used agents with disjoint special
interests together with uniform agents in a lower bound for divisible
goods. Aumann and Dombb~\cite{AD10,AD15} studied the price of fairness
with connected pieces. Their workshop paper gives the upper bound
\(r/2+1-o(1)\) for both prices~\cite[Theorem~1 and Corollary~2]{AD10}.
The observation preceding program~(1) in their proof of Theorem~1
already gives the integer cut inequality used below. In
Section~\ref{sec:ef} we optimize it with the integer counts retained
and construct profiles realizing the resulting bound in the limit.

Arzi, Aumann, and Dombb~\cite[Theorems~6 and~7]{AAD} used a count of
boundaries to rule out strict improvement for every agent over a
complete envy-free division. They also gave a construction forcing
the cuts of such a division using one uniform agent and \(n-1\)
agents concentrated near cuts. Our construction must accommodate
prescribed numbers of cuts in the different specialist intervals.
Long regions of constant density force the specialists to share in
any strict improvement enjoyed by all background agents. Small private
intervals raise unconstrained welfare while preserving the forced cuts.

Section~\ref{sec:lower} adds a private prefix to the proportionality
example of Aumann and Dombb~\cite[Proposition~3]{AD10}. The prefix
contributes almost one unit of unconstrained welfare, yet at most one
agent can use it in a proportional allocation. For the upper bounds,
Section~\ref{sec:estimate} quantifies the loss in the cut inequality
when the ratios \(y_i/x_i\) for \(i\in H\) deviate from \(r\).
Section~\ref{sec:exchange} converts excess contributions at shared
cells into exchanges. We first use them under \eqref{eq:hall} in
Section~\ref{sec:restricted} and then analyze their original owners
to prove Theorem~\ref{thm:obstruction} in Section~\ref{sec:obstruction}.

\section{Existence and matching}\label{sec:prelim}

We record two facts used throughout. The first is the argument of
Simmons presented by Su~\cite[Sections~2--4]{Su}.

\begin{lemma}\label{lem:exist}
Every profile admits an envy-free allocation, and all three welfare
maxima are attained.
\end{lemma}

\begin{proof}
A point of the simplex
\(\{q\in\mathbb R_{\ge0}^n:\sum_jq_j=1\}\) specifies the cell
lengths in order. Subdivide the simplex barycentrically and iterate.
At each stage a vertex is the barycenter of a face of the preceding
triangulation. Assign it to agent \(1+\dim F\) for that face \(F\).
The vertices of a maximal small simplex come from a nested chain of
faces, one in each dimension, so each agent occurs once. The mesh
shrinks by a factor at most \(1-1/n\) at each step. Indeed, for nested
faces with \(a<b\) vertices, the larger barycenter is the convex
combination of the smaller barycenter and the average of the other
vertices with weights \(a/b\) and \(1-a/b\).

Label each vertex by a favorite cell of its assigned agent at the
specified lengths. A zero coordinate cannot be chosen. By Sperner's
lemma there is a fully labeled small simplex. To recall the parity
argument, the assertion that their number is odd holds for a point.
Count incidences of maximal simplices with facets carrying all labels
\(1,\ldots,n-1\). Interior facets count twice. On the boundary such
facets must lie on \(q_n=0\), where their number is odd by induction.
A fully labeled simplex contributes once, a simplex with exactly
these \(n-1\) labels contributes twice, and all others contribute zero.

Choose one fully labeled simplex at each stage. Along a subsequence
the bijection between agents and labels is constant, and all vertices
converge to a common length vector by compactness and the mesh bound.
Nonatomicity gives continuity of interval values in both endpoints,
so the favorite-cell inequalities persist in the limit. This proves
envy-free existence and hence proportional existence. For each of
the finitely many assignments, the constraints are closed and welfare
is continuous on the compact simplex, proving attainment.
\end{proof}

\begin{lemma}[Hall~\cite{Hall}]\label{lem:hall}
A finite bipartite graph has a matching covering its left side if and
only if every subset of that side has at least as many neighbors as
vertices.
\end{lemma}

\begin{proof}
Necessity follows by counting. If a maximum matching misses a left
vertex, start there and follow unmatched edges to the right and
matched edges to the left. Every reached right vertex is matched,
since otherwise an alternating path augments the matching. All
neighbors of the reached left vertices are reached, and their partners
are exactly the reached left vertices other than the start. The
reached left set therefore violates the condition.
\end{proof}

\section{The exact price of envy-freeness}\label{sec:ef}

Let \(F_n\) denote the finite maximum in Theorem~\ref{thm:ef}.
Throughout this section \(r\ge1000\). For fixed \(k\), changing two
counts \(a,b\) with \(a+2\le b\) to \(a+1,b-1\) decreases the
reciprocal sum by
\[
 \frac{1}{(a+1)(a+2)}-\frac{1}{b(b+1)}>0.
\]
The sum of squares decreases at each step, so we reach balanced
counts. Thus evaluating \(F_n\) requires only one tuple for each
\(k\). For \(k=\lfloor r\rfloor\) every balanced count satisfies
\(d_i+1\ge k\). The numerator is at least \(r-k/n\) and the
denominator at most \(2-k/n\), whence \(F_n\ge r/2\).

\subsection{Allocating all cuts to the positive terms}

Fix an envy-free \(X\) and an optimal \(Y\), with own-piece values
\(x_i\) and \(y_i\), respectively. Let \(d_i\) be the number of cuts
of \(X\) strictly inside \(Y_i\). The cut inequality of
Aumann and Dombb~\cite[p.~5]{AD10} is
\begin{equation}\label{eq:cuts}
 \sum_{i=1}^n d_i\le n-1,\qquad
 y_i\le \min\{1,(d_i+1)x_i\}.
\end{equation}
Indeed, at most \(d_i+1\) cells meet \(Y_i\) in positive length and
each is worth at most \(x_i\) to agent \(i\).

Set \(T=F_n\), \(K=\{i:d_i+1>T\}\), \(k=|K|\), and
\(\ell=\sum_{i\notin K}d_i\). For \(i\in K\) the function
\(\min\{1,(d_i+1)x\}-Tx\) is maximized at \(x=1/(d_i+1)\).
For the other agents the slope \(d_i+1-T\) is nonpositive, and
\(x_i\ge1/n\). Hence
\begin{equation}\label{eq:integer}
 \sum_i(y_i-Tx_i)
 \le k-T\sum_{i\in K}\frac{1}{d_i+1}
     +\frac{(n-k)(1-T)}{n}+\frac{\ell}{n}.
\end{equation}

Suppose the right side is positive. Dropping the reciprocal sum
and using \(\ell<n\) gives \(k+2>T(1-k/n)\). If \(k<r/3\), the
left side is less than \(r/3+2\) and the right side is at least
\(r/2-1/6\), a contradiction. Thus \(k\ge r/3\). Also \(k<n\)
because each count on \(K\) is positive.

Increase a smallest count on \(K\) by one at a time until these
counts sum to \(n-1\). Before each increase the smallest count is at
most \(n/k\le3r\), so the first two terms on the right of
\eqref{eq:integer} increase by at least
\[
 \frac{T}{(3r+1)(3r+2)}\ge\frac1n .
\]
There are at least \(\ell\) increases by \eqref{eq:cuts}. Thus, for
the resulting counts \(d'_i\), even after deleting the term \(\ell/n\)
we have
\[
 k+\frac{n-k}{n}
 >T\left(\frac{n-k}{n}+\sum_{i\in K}\frac{1}{d'_i+1}\right).
\]
This contradicts the definition of \(T\). Consequently
\(\OPT\le F_n\sum_i x_i\) for every envy-free \(X\), proving
\(E_n\le F_n\).

\subsection{Profiles forcing the grid}\label{sec:rigid}

Take a balanced maximizing tuple. By Cauchy--Schwarz,
\[
 \sum_{i=1}^k\frac{1}{d_i+1}\ge\frac{k^2}{n-1+k}.
\]
Since \(F_n\ge r/2\) and \(k<n\), we have
\(k+1\ge k^2/(4r)\), which implies \(k\le5r\).
In particular, \(d_i\ge\lfloor(n-1)/(5r)\rfloor\ge5\).
This ensures that each specialist in the construction has a long
interval on which its density is constant.

Partition the cake into \(n\) equal cells numbered from the left.
For \(1\le i\le k\), put
\[
 s_i=1+\sum_{j<i}d_j,\qquad u_i=\frac{1}{d_i+1}.
\]
Specialist \(i\) uses the cells from \(s_i\) through \(s_i+d_i\),
inclusive. The last of these for \(i<k\) is the first for \(i+1\).
Give the left half of this shared cell to \(i\) and the right half
to \(i+1\) in defining their supports. Reserve the left half of cell
one as a prefix and give its right half to specialist one. Every
other unshared cell belongs in full to its sole user. The resulting
supports partition the suffix into intervals since \(s_k+d_k=n\).
Specialist \(i\) distributes mass \(u_i\) uniformly on its part of
each incident cell and has no mass elsewhere.

Divide the prefix into \(n-k\) positive-length private intervals,
one for each background agent. Fix \(0<\eta<1\). Each background
agent distributes \((1-\eta)/n\) uniformly on its private interval,
\(\eta/n\) uniformly on the whole first cell, and \(1/n\) uniformly
on each other cell. Its density is strictly positive and equals one
outside the first cell. Every background agent values each cell at
\(1/n\). Assign each specialist a distinct interior cell of its
support and distribute the remaining cells arbitrarily among the
background agents. This is envy-free.

\begin{lemma}\label{lem:rigid}
Every envy-free allocation for this profile has the prescribed grid
cuts.
\end{lemma}

\begin{proof}
Suppose some cut differs from its grid position. If any cut is to
the right of its grid position, take the first such cut. The piece
ending there contains the corresponding whole grid cell and extra
positive length, since its left endpoint is at or to the left of the
preceding grid point. Otherwise take the last cut to the left of its
grid position and the piece starting there. The same conclusion
holds, with the outer endpoints treated as fixed cuts. By strict
positivity, every background agent values this piece above \(1/n\)
and hence must receive more than \(1/n\).

Suppose specialist \(i\) receives at most \(u_i\). On the union of
cells \(s_i+1,\ldots,s_i+d_i-1\) its density is \(nu_i\).
Envy-freeness limits the length of overlap of every piece with this
region to \(1/n\). The region has length at least \(4/n\), so at
least four pieces overlap it in positive length. At most two extend
outside it. Of at least two pieces wholly inside, at most one goes
to \(i\). Other specialists value these pieces at zero and must
receive positive utility. Thus a background agent gets a piece of
length at most \(1/n\) outside the first cell, contradicting the
strict inequality just proved.

It follows that each specialist receives more than \(u_i\).
Every agent now receives strictly more than its maximum value for
any grid cell. Each piece must therefore contain a grid cut strictly
inside it. Disjoint interiors would require \(n\) distinct grid cuts
among \(n-1\).
\end{proof}

By Lemma~\ref{lem:rigid} each agent must receive a favorite grid cell, so
\(\EF=(n-k)/n+\sum_i u_i\), where the sum runs over specialists.
Assigning private intervals and specialist supports to their owners
gives welfare at least \(k+(n-k)(1-\eta)/n\). Letting \(\eta\downarrow0\)
at fixed \(n\) proves \(E_n\ge F_n\).

\subsection{The additive term}

For \(1\le k\le5r\), set \(z=k/r\). Replacing the reciprocal sum
by \(k^2/(n-1+k)\) gives an upper bound on the objective. Its
denominator is \(1+z^2-(z+z^3)/r+O(r^{-2})\), uniformly for these
\(k\), and its numerator is \(rz+1-z/r\). Division gives
\begin{align*}
 \frac{k+(n-k)/n}{(n-k)/n+k^2/(n-1+k)}
 &=r\frac{z}{1+z^2}+\frac{1}{1+z^2}
   +\frac{z(z+z^3)}{(1+z^2)^2}+O(1/r)\\
 &=\frac r2+1-\frac{r(z-1)^2}{2(1+z^2)}+O(1/r).
\end{align*}
For \(k=\lfloor r\rfloor\), write \(d_i+1=\mu+e_i\) for the
balanced tuple, with \(\mu=(n-1+k)/k\), \(|e_i|\le1\), and
\(\sum_i e_i=0\). Summing the identity
\[
 \frac{1}{\mu+e_i}=\frac1\mu-\frac{e_i}{\mu^2}
      +\frac{e_i^2}{\mu^2(\mu+e_i)}
\]
shows that the true reciprocal sum exceeds the replacement by
\(O(r^{-2})\). This changes the ratio by \(O(1/r)\), and
\(z=1+O(1/r)\) makes the quadratic loss \(O(1/r)\) as well.
This proves Theorem~\ref{thm:ef}. In particular, every maximizing
choice satisfies \(k/r\to1\).

The same profiles illustrate the scope for improvement under
proportionality. Pair successive specialists \(i,j=i+1\), starting
with \(i=1\). Give \(i\) the cell immediately preceding their shared
cell and its own half of the shared cell, and give \(j\) the other
half. This yields \(2u_i,u_j\) on two cells. An unpaired specialist
takes an interior cell. All these cells are distinct across pairs,
and the remaining \(n-k\) cells go to the background agents.
Balancing gives \(u_i\sim1/r\) uniformly, so this proportional
allocation has welfare \(5/2+o(1)\), whereas \(\EF=2+o(1)\).

\section{A private prefix for proportionality}\label{sec:lower}

First consider the construction of
Aumann and Dombb~\cite[Proposition~3]{AD10} when \(k=r\) is integral.
There are \(k\) specialists, each uniform on a different one of \(k\)
equal blocks, and \(n-k\) agents uniform on the cake. The pointwise
density bound gives \(\OPT=k\), attained by assigning the blocks to
their specialists. In a proportional allocation the uniform agents
take total length \(q\ge1-1/r\), so welfare is at most
\(q+k(1-q)\le2-1/r\). Equality holds by splitting each block equally
among its specialist and \(r-1\) uniform agents. The ratio is
\(r/2+1/4+O(1/r)\).

We increase the numerator while keeping the first two terms of the
denominator at this scale. Let \(k\) be a nearest integer to \(r\),
\(b=n-k\), and \(0<a<1\). Partition the left half of the cake into
\(b\) positive-length private intervals. Call the right half the
suffix and measure length there in units in which it has length one.
Each of \(b\) background agents has mass \(a/n\) uniformly distributed
on its own private interval and constant density \(s=1-a/n\) on the
suffix in these units. Each of \(k\) specialists is uniform on a
different one of \(k\) equal suffix blocks. All unmentioned densities
vanish. Assigning the private intervals and blocks to their owners
maximizes density pointwise, giving an optimal \(Y\) with
\[
 \OPT=k+\frac{ba}{n}.
\]

Every proportional piece must meet the suffix in positive length,
since even the whole prefix is worth less than \(1/n\) to every
agent. At most one such piece can meet the prefix in positive length.
If the background agents take total suffix length \(q\), their
combined utility is at most \(sq+a/n\) and at least \(b/n\).
Hence \(q\ge(b-a)/(n-a)\). The specialists receive at most \(k(1-q)\)
in total. Since \(k>s\), this gives
\begin{equation}\label{eq:prefix}
 \PROP\le k-(k-s)\frac{b-a}{n-a}+\frac an
       =\frac{k^2}{n-a}+\frac bn .
\end{equation}

The \(n-1\) common background quantiles at levels \(j/n\),
\(1\le j<n\), all lie in the suffix, at suffix coordinates
\((j-a)/(n-a)\). They yield a grid witnessing \eqref{eq:equal}.
Indeed, every private interval is worth less than \(1/n\) to its
owner, whereas each specialist has value one on its optimal interval
and thus at least \(1/n\) on some intersection with a cell. The
roles for this \(Y\) and grid agree with the construction.

Taking \(a\uparrow1\) for each fixed \(n\) in the ratio bound from
\eqref{eq:prefix}, we obtain
\begin{equation}\label{eq:proplower}
 P_n^{(1)}\ge\frac{k+b/n}{b/n+k^2/(n-1)}
          =\frac r2+\frac34+O(1/r).
\end{equation}
In fact, writing \(k=r+w\) with \(|w|\le1/2\), the numerator is
\(r+w+1+O(1/r)\) and the denominator is
\(2+(2w-1)/r+O(r^{-2})\). The terms involving \(w\) cancel at
constant order. The one-sided limit is essential. At \(a=1\)
each private interval already meets its owner's threshold and \(Y\)
itself is proportional.

Together with \(P_n\le E_n\), this proves the unconditional bounds
of Theorem~\ref{thm:prop} and the lower bound for all three
restricted prices.

The two constructions identify the scale of the remaining gap.
For the same nearest integer \(k\), the numerator in
\eqref{eq:proplower} agrees with the numerator in
Theorem~\ref{thm:ef}. Up to \(O(r^{-2})\) from balancing, the
difference between the proportional lower bound's denominator and
the envy-free formula's denominator is
\[
 \frac{k^2}{n-1}-\frac{k^2}{n-1+k}
 =\frac{k^3}{(n-1)(n-1+k)}=\frac1r+O(r^{-2}).
\]
Both denominators tend to two and the numerator is \(r+O(1)\).
Thus this difference accounts for \(1/4+O(1/r)\) in the ratios.
The extra \(k\) in \(n-1+k\) comes from counting one cell in addition
to the interior cuts of each specialist interval. In the construction
of Section~\ref{sec:rigid}, consecutive specialists share a cell at
each of their \(k-1\) common boundaries.

\section{A quantitative cut estimate}\label{sec:estimate}

The remaining proofs use a common comparison. Fix an optimal \(Y\),
a grid \(\grid\), and numbers \(x_i\) satisfying
\begin{equation}\label{eq:comparison}
 x_i\ge1/n,\qquad v_i(C\cap Y_i)\le x_i\quad(C\in\grid),
 \qquad \sum_i x_i\le\PROP .
\end{equation}
An envy-free allocation gives such a comparison by taking its cells
and own-piece utilities. Under \eqref{eq:hall} we will instead use
\(x_i=\max\{w_i,1/n\}\). For either application write \(y_i=v_i(Y_i)\)
and let \(d_i\) count the grid cuts strictly inside \(Y_i\).
Inequality~\eqref{eq:cuts} continues to hold since it suffices to
bound the value of each intersection.

Take \(r\ge1000\), \(0\le\eps<1/4\), \(c=3/4+\eps\), and
\(R=r/2+c\). Define
\[
 G=\PROP-\sum_i x_i,\qquad \beta=\OPT-R\PROP .
\]
Thus \(G\ge0\). We assume \(\beta>0\) in the estimates below. Put
\begin{align*}
 t_i&=y_i/x_i, & H&=\{i:t_i>R\}, & L&=[n]\setminus H,\\
 h&=|H|, & D&=\sum_{i\in H}t_i, & \ell&=\sum_{i\in L}d_i .
\end{align*}
We refer to the agents in \(H\) and \(L\) as high and low,
respectively. This distinction depends on the ratio \(t_i\).
In particular, when using a grid satisfying \eqref{eq:hall} we
will need to check which high agents are specialists.

For \(i\in L\),
\begin{equation}\label{eq:low}
 y_i-Rx_i\le\frac{1-R+d_i}{n}.
\end{equation}
For \(1+d_i\le R\) this follows from \eqref{eq:cuts} and
\(x_i\ge1/n\). Otherwise the right side is positive and the left
side is nonpositive. For \(i\in H\), expand \(1-R/t_i\) about \(r\)
with its exact remainder to get
\begin{align*}
 y_i-Rx_i
 &=y_i(1-R/t_i)\\
 &=1-\frac{2R}{r}+\frac{Rt_i}{n}
   -\frac{R(t_i-r)^2}{nt_i}-(1-y_i)(1-R/t_i).
\end{align*}
The two subtracted terms give nonnegative sums
\[
 U=\sum_{i\in H}\frac{R(t_i-r)^2}{nt_i},\qquad
 V=\sum_{i\in H}(1-y_i)(1-R/t_i).
\]
Here \(U\) measures deviations of \(t_i\) from \(r\), while \(V\)
records the loss from \(y_i<1\).

\begin{lemma}\label{lem:estimate}
Under \eqref{eq:comparison} and \(\beta>0\),
\begin{equation}\label{eq:master}
 0<RG+\beta
 \le 1+h\left(-\frac{2c}{r}+\frac{R-1}{n}\right)
      +\frac Rn(D-n)+\frac{\ell}{n}-U-V .
\end{equation}
Moreover,
\begin{align}
 h&\le3r,\qquad
 U+V+\frac{R-1}{n}\ell+RG\le3,\qquad
 rG\le6,\qquad \ell/R\le13,\label{eq:budget}\\
 -4r&\le D-n\le3r,\qquad
 \sum_{i\in H}|t_i/r-1|\le2\sqrt{rU},\qquad
 |h-r|\le4+2\sqrt{rU}.\label{eq:concentrate}
\end{align}
\end{lemma}

\begin{proof}
Summing the two agent bounds gives \eqref{eq:master} since
\(\sum_i(y_i-Rx_i)=RG+\beta\). By \eqref{eq:cuts},
\[
 h(R-1)\le n-1,\qquad D\le n-1-\ell+h .
\]
We have \(r/2\le R\le0.51r\) and \(R-1\ge0.49r\), so \(h\le3r\).
The coefficient of \(h\) in \eqref{eq:master} is negative.
Inserting \(D-n\le h-1-\ell\) and dropping negative terms gives
\[
 U+V+\frac{R-1}{n}\ell+RG\le1+\frac{Rh}{n}\le3.
\]
Thus \(rG\le6\) and \(\ell/R\le3n/((R-1)R)\le13\).
Equation~\eqref{eq:master} also gives
\(D-n>-(n+\ell)/R\ge-4r\), and \(D-n\le h\le3r\).
By Cauchy--Schwarz,
\[
 \sum_{i\in H}|t_i/r-1|
 \le\sqrt{D\,U/R}\le2\sqrt{rU},
\]
using \(D\le2n\). Finally,
\(\lvert h-D/r\rvert\le\sum_{i\in H}|t_i/r-1|\) and
\(|D/r-r|\le4\), proving \eqref{eq:concentrate}.
\end{proof}

\section{Exchanges at shared cells}\label{sec:exchange}

Continue under the hypotheses of Lemma~\ref{lem:estimate}.
The quantity \(D\) is a sum over cells of the normalized values
\(v_i(C\cap Y_i)/x_i\) for high agents. Each summand is at most one.
To have \(D>n\), some cells must contribute for more than one high
agent. We show that the excess \(D-n\) also accounts for the cost of
using the cell immediately to the left of each such cell.

Every high interval \(Y_i\) meets at least \(t_i>R\) cells in
positive length. A cell cannot meet three high intervals in positive
length, since it would contain the middle one. Call a cell \emph{shared}
if it meets two high intervals in positive length and let \(\Bset\)
be the set of shared cells. For \(B\in\Bset\), denote the corresponding
high agents in order by \(i,j\). They are consecutive in the order
of \(H\), even if low intervals intervene. The cell \(B\) is the
last cell meeting \(Y_i\) and the first meeting \(Y_j\), counting
only positive lengths. Its predecessor \(A=A(B)\) lies inside \(Y_i\),
since \(Y_i\) meets more than three cells. For the same reason the
sets \(\{A(B),B\}\) are pairwise disjoint as \(B\) varies.

Define the fractions
\[
 a_B=\frac{v_i(B\cap Y_i)}{x_i},\qquad
 b_B=\frac{v_j(B\cap Y_j)}{x_j},\qquad
 p_B=\frac{v_i(A)}{x_i},\qquad
 g_B=a_B+b_B+p_B-2.
\]
Each fraction belongs to \([0,1]\) by \eqref{eq:comparison}.
In particular \(g_B\le\min\{a_B,b_B,p_B\}\le1\).
We use the two intervals
\begin{equation}\label{eq:intervals}
 I_i(B)=(A\cup B)\cap Y_i,\qquad I_j(B)=B\cap Y_j.
\end{equation}
The first starts at the left endpoint of \(A\), the second ends at
the right endpoint of \(B\), and any gap between them can be given
to either agent. Before such an extension their combined gain over
\(x_i+x_j\) is
\begin{equation}\label{eq:gain}
 \Delta_B=(p_B+a_B-1)x_i+(b_B-1)x_j .
\end{equation}

\begin{lemma}\label{lem:exchange}
With this notation,
\begin{equation}\label{eq:shared}
 D-n\le\sum_{B\in\Bset}g_B,\qquad
 |r\Delta_B-g_B|\le |rx_i-1|+|rx_j-1|\quad(B\in\Bset).
\end{equation}
\end{lemma}

\begin{proof}
For each cell \(C\), subtract one from
\(\sum_{i\in H} v_i(C\cap Y_i)/x_i\). A shared cell contributes
\(a_B+b_B-1\), its predecessor contributes \(p_B-1\), and all
unpaired cells contribute at most zero. Summing proves the first
bound. The coefficients in \eqref{eq:gain} sum to \(g_B\) and have
absolute value at most one, proving the second.
\end{proof}

\section{Proportionality under the matching condition}\label{sec:restricted}

We first prove that \eqref{eq:hall} permits the simultaneous use
of disjoint exchanges. We then bound \(D-n\) in terms of \(G,U,V\)
and use the negative terms in \eqref{eq:master} to control the error.

\subsection{Reserving intervals and matching the remaining agents}

For a fixed \(Y,\grid\), call \(Y_i\cap C_j\) a \emph{qualifying
fragment} for specialist \(i\) if its value to \(i\) is at least
\(1/n\). Different specialists may choose fragments in the same cell.

\begin{proposition}\label{prop:robust}
Condition~\eqref{eq:hall} holds if and only if, for every choice
of one qualifying fragment per specialist, deleting all cells
containing these choices leaves a matching of all background agents
to cells they value at least \(1/n\).
\end{proposition}

\begin{proof}
Retain one choosing specialist per deleted cell. These specialists
are distinct, so the deleted cells in \(N(S)\) are matched to
specialists by qualifying edges. At most \(\rho(S)\) neighbors
of \(S\) are deleted. Condition~\eqref{eq:hall} and
Lemma~\ref{lem:hall} give the required matching.

Conversely, if \eqref{eq:hall} fails for \(S\), take a maximum
matching of specialists into \(N(S)\) along qualifying edges.
Have its matched specialists choose the indicated fragments and
let all other specialists choose arbitrarily among their qualifying
fragments. At most \(|N(S)|-\rho(S)<|S|\) neighbors remain for \(S\).
\end{proof}

Now fix witnesses \(Y,\grid\) for \eqref{eq:hall} and set
\(x_i=\max\{w_i,1/n\}\). For each specialist reserve a fragment
attaining \(w_i\). These intervals have disjoint interiors, since
they lie in the respective \(Y_i\). By Proposition~\ref{prop:robust}
we can match the background agents to untouched acceptable cells.
Extend the resulting intervals to a partition by giving each internal
gap to its left neighbor and the two outer gaps to the extreme agents.
No utility decreases. This proves \(\PROP\ge\sum_i x_i\) and hence
\eqref{eq:comparison}.

Take \(\eps=0\), so \(R=r/2+3/4\). If \(\beta\le0\) the desired
upper bound holds. Suppose henceforth that \(\beta>0\), and use
the notation of Sections~\ref{sec:estimate} and~\ref{sec:exchange}.

\begin{lemma}\label{lem:simultaneous}
Let \(\mathcal F\subseteq\Bset\) consist of agent-disjoint pairs of
specialists such that for each corresponding \(A,B,i,j\),
\begin{equation}\label{eq:qualify}
 v_i(A)\ge1/n,\qquad v_j(B\cap Y_j)\ge1/n .
\end{equation}
Then \(\sum_{B\in\mathcal F}\Delta_B\le G\).
\end{lemma}

\begin{proof}
Replace the two original reservations for each selected pair by
\eqref{eq:intervals}, without extending them yet. All reservations
still lie in their respective optimal intervals. To identify cells
to delete, let each unchanged specialist choose its original fragment
and let each changed pair \(i,j\) choose \(A\) and \(B\cap Y_j\),
respectively. These choices qualify by \eqref{eq:qualify}.
The cells they use are exactly the cells meeting the new reservations
in positive length. In particular, although \(I_i(B)\) extends into
\(B\), that cell is already used by \(j\). Repeated choices of a
cell are allowed in Proposition~\ref{prop:robust}.

Match the background agents to untouched cells and extend to a
partition as before. Each agent receives at least \(1/n\) and
the welfare is at least
\(\sum_i x_i+\sum_{B\in\mathcal F}\Delta_B\). The definition of
\(G\) gives the result.
\end{proof}

\subsection{An explicit remainder}

View each shared cell as an edge \(ij\) of the path on the high
agents in their spatial order. For \(i\in H\) put
\[
 \delta_i=|rx_i-1|,\qquad
 e_i=\begin{cases}
 \delta_i,&\delta_i<1/2,\\
 1,&\delta_i\ge1/2 .
 \end{cases}
\]
Call an edge eligible if \(g_B>2/r\) and
\(\delta_i,\delta_j<1/2\). Both endpoints then have
\(x_i,x_j>1/(2r)>1/n\), so they are specialists. Moreover
\(p_B,b_B\ge g_B>2/r\), which proves \eqref{eq:qualify}.

For each eligible edge, Lemma~\ref{lem:exchange} gives
\(g_B\le r\Delta_B+e_i+e_j\). For any other edge,
\(g_B\le 2/r+e_i+e_j\), since either \(g_B\le2/r\) or an endpoint
has \(e_i=1\) or \(e_j=1\). Color the edges of the entire path
alternately with two colors. For each color apply
Lemma~\ref{lem:simultaneous} to all eligible edges of positive gain
in that color. Their gains sum to at most \(G\) per color.
There are at most \(h-1\) edges and each vertex occurs at most twice.
Consequently
\begin{equation}\label{eq:path}
 D-n\le 2rG+\frac{2h}{r}+2\sum_{i\in H}e_i .
\end{equation}

We estimate the last sum by the terms lost in \eqref{eq:master}.
If \(t_i<3r/4\), then \(e_i\le1\le4|t_i/r-1|\).
If \(t_i\ge3r/4\), then \(1-R/t_i\ge1/4\), and
\begin{align*}
 e_i&\le2\delta_i
 \le 2\frac{|t_i/r-1|+1-y_i}{t_i/r}\\
 &\le4|t_i/r-1|+16(1-y_i)(1-R/t_i).
\end{align*}
With \(z=\sqrt{rU}\), \eqref{eq:concentrate} now gives
\[
 \sum_{i\in H}e_i\le8z+16V .
\]

Set \(\lambda=(2cr-R+1)/R=(r+1/4)/R\le2\).
Then \(n/R-\lambda r=-r/(4R)\le0\).
Multiplying \eqref{eq:master} by \(n/R\) and inserting
\eqref{eq:path} gives
\begin{align*}
 \frac nR\beta
 &\le\frac nR-\lambda h-(n-2r)G
      +6+16z+32V+\frac{\ell}{R}-\frac nR(U+V)\\
 &\le2|h-r|+19+16z-1.96z^2\\
 &\le27+20z-1.96z^2\\
 &\le27+\frac{100}{1.96}<79 .
\end{align*}
In the first two lines we used \(h\le3r\), \(\ell/R\le13\),
\(n/R\ge1.96r\), and the nonpositivity of the combined coefficients
of \(G\) and \(V\). The third line follows from
\eqref{eq:concentrate}, and the last by completing the square.
Since \(\PROP\ge1\) and \(R/n\le0.51/r\),
\[
 \frac{\OPT}{\PROP}-R=\frac{\beta}{\PROP}
 <\frac{79(0.51)}{r}<\frac{42}{r}.
\]
Taking the restricted supremum and using \eqref{eq:proplower}
completes the proof of Theorem~\ref{thm:prop}.

\section{A necessary obstruction for general profiles}\label{sec:obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Fix \(0<\eps<1/4\) and a sequence as in the theorem. Use the cells
of \(X\) as the grid and take \(x_i=v_i(X_i)\). Envy-freeness gives
\eqref{eq:comparison}, and the ratio assumption gives \(\beta>0\).
All estimates below apply for sufficiently large \(n\) and are
uniform over the choices of \(X,Y\).

\paragraph{Concentration of the high agents.}
Equations~\eqref{eq:budget} and~\eqref{eq:concentrate} give
\(h=r+O(\sqrt r)\) and \(\ell=O(r)\). In particular,
\[
 |L\setminus L_0|\le\ell/\sqrt r=O(\sqrt r).
\]
Call a high agent regular if both \(|t_i/r-1|\) and \(1-y_i\)
are at most \(r^{-1/8}\). By \eqref{eq:concentrate}, at most
\(2r^{1/8}\sqrt{rU}\) agents fail the first test. Among the others,
\(1-R/t_i=1/2+o(1)\) uniformly, so \(V\le3\) excludes at most
\(O(r^{1/8})\) further agents. Thus all but \(o(r)\) high agents are
regular, and on the regular set \(rx_i=y_i/(t_i/r)=1+o(1)\) uniformly.

\paragraph{Accounting for losses on the remaining cells.}
Let
\[
 S_0=\sum_{i\in L_0}(x_i-1/n),\qquad W=G+S_0 .
\]
Here \(S_0\) is the most that can be lost by reducing the guarantees
of \(L_0\) to \(1/n\). We claim
\begin{equation}\label{eq:excess}
 D-n\ge4\eps r+2rV+nW-o(r).
\end{equation}
For \(i\in L_0\), \eqref{eq:cuts} yields the improvement
\[
 y_i-Rx_i\le\frac{1-R+d_i}{n}
       -(R-1-\sqrt r)(x_i-1/n)
\]
to \eqref{eq:low}. Thus we may subtract
\((R-1-\sqrt r)S_0\) on the right of \eqref{eq:master}.
The argument giving \eqref{eq:budget} now also bounds
\((R-1-\sqrt r)S_0\) by three. In particular \(W=O(1/r)\), and
\[
 RG+(R-1-\sqrt r)S_0=RW-(1+\sqrt r)S_0=RW-o(1).
\]
Since \(h/r\to1\), the constant and \(h\) terms on the right of
\eqref{eq:master} sum to \(1-2c+1/2+o(1)=-2\eps+o(1)\).
Using \(\ell=O(r)\) and dropping \(-U\) gives
\[
 0<\beta\le-2\eps+\frac Rn(D-n)-V-RW+o(1).
\]
Multiplication by \(n/R=2r+O(1)\), with \(V=O(1)\), proves
\eqref{eq:excess}.

\paragraph{Controlling the owners of the two cells.}
Let \(M\) count high agents whose own cell \(X_i\) has zero-length
intersection with \(Y_i\). For any such agent \(1-y_i\ge x_i\),
since the intersection is null. For a regular agent of this type,
\[
 2r(1-y_i)(1-R/t_i)\ge 2rx_i(1-R/t_i)=1+o(1).
\]
There are only \(o(r)\) irregular high agents and \(h=O(r)\).
Consequently \(2rV\ge M-o(r)\).

Discard each shared cell \(B\) for which \(A(B)\) or \(B\) belongs
in \(X\) to a high agent other than the two indicated by \(B\).
Such an owner is counted by \(M\), since \(A(B)\) lies inside
\(Y_i\) and the only high intervals meeting \(B\) in positive length
are \(Y_i,Y_j\). The two-cell sets are disjoint, and each owner has
only one cell. Hence at most \(M\) edges are discarded. Discarding
also the edges using cells of \(L\setminus L_0\) costs \(O(\sqrt r)\)
more. Finally, discard edges incident to irregular high agents.
There are \(o(r)\) of these edges since the maximum degree is two.
Each discarded term \(g_B\) is at most one, so \eqref{eq:shared}
and \eqref{eq:excess} leave a sum of at least
\[
 4\eps r+nW-o(r).
\]

\paragraph{Selecting profitable pairs.}
Keep only edges with \(g_B\ge\eps+rW\). The terms below this
threshold sum to at most
\[
 h(\eps+rW)=\eps r+nW+o(r),
\]
using \(h=r+O(\sqrt r)\) and \(W=O(1/r)\).
Each kept term is at most one, so at least \(3\eps r-o(r)\) edges
remain. Repeatedly select an edge and remove it and its at most two
incident neighbors. The selected family consists of
\(\Omega_\eps(r)\) agent-disjoint pairs.

For each selected pair, \(p_B+a_B\ge1+\eps\) and \(b_B\ge\eps\)
because \(g_B\ge\eps\). The intervals in \eqref{eq:intervals}
give utilities \((p_B+a_B)x_i\) and \(b_Bx_j\), both greater than
\(1/n\) for large \(n\) by regularity. Also, \eqref{eq:shared}
and the uniform estimate on \(rx_i\) give
\[
 r\Delta_B\ge g_B-o(1)\ge rW+\eps/2 .
\]
Extending across the gap within \(A\cup B\) therefore gives an
exchange of gain at least \(W+\eps/(2r)\). The ownership and
disjointness properties hold by the preceding deletions.

\paragraph{Failure of all remaining matchings.}
Take any \(s\ge1\) pairs from the selected family. A matching of
the remaining agents to the remaining cells at the stated thresholds
would lose at most \(S_0\) from their original utilities. Combining
it with the exchanges would give a proportional allocation of welfare
at least
\[
 \sum_i x_i+s\left(W+\frac{\eps}{2r}\right)-S_0
 \ge \PROP+\frac{\eps}{2r},
\]
a contradiction. The ownership property allows all remaining agents
outside \(L_0\) to keep their original cells. This leaves exactly
\(|L_0|\) available cells, obtained from the original cells of
\(L_0\) and the participating agents by removing the exchanged cells.
A matching of \(L_0\) to these cells at \(1/n\) would yield the
forbidden matching. Lemma~\ref{lem:hall} now gives a deficient
subset of \(L_0\).
\end{proof}

\section{Discussion and open problems}

The balance of the integer counts in Theorem~\ref{thm:ef} reduces the
exact price to a maximum over \(n-1\) choices of \(k\). The forced
grid shows why retaining the contribution of an extra cell for each
specialist is sharp for envy-freeness. Under proportionality a shared
cell permits a change of cuts, and the welfare gain from many such
changes can be used simultaneously under \eqref{eq:hall}.

For unrestricted proportionality the bounds are
\[
 \frac34\le\liminf_{n\to\infty}\left(P_n-\frac{\sqrt n}{2}\right)
 \le\limsup_{n\to\infty}\left(P_n-\frac{\sqrt n}{2}\right)\le1 .
\]
It remains open whether the upper limit equals \(3/4\), or even
whether the difference converges. Theorem~\ref{thm:obstruction}
locates a necessary obstruction on every envy-free grid of a
putative sequence exceeding \(3/4\) by a fixed margin. The obstruction
concerns reassignment of intact cells. A cell missing from an agent's
neighborhood can have value arbitrarily close to \(1/n\) from below.
Thus the size of a Hall deficiency alone gives no estimate of the
utility needed to make the missing assignments feasible. The remaining
question is whether moving the cuts can restore proportionality at a
welfare cost small enough to preserve a gain from the exchanges.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}